\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}

\setlist{itemsep=1pt,topsep=3pt}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{fact}[theorem]{Fact}

\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}

\newcommand{\ecc}{\operatorname{ecc}}
\newcommand{\val}{\operatorname{val}}
\newcommand{\Ot}{\tilde O}

\newcommand{\Et}{\tilde E}
\newcommand{\Gh}{\hat G}
\newcommand{\walk}{\operatorname{walk}}
\newcommand{\dep}{\operatorname{depth}}
\newcommand{\err}{\mathrm{err}}

\title{Approximate Eccentricities of Weighted Planar Networks\\ in $\tilde O(D/\varepsilon^5)$ Rounds}
\hypersetup{pdftitle={Approximate Eccentricities of Weighted Planar Networks in O~(D/eps\textasciicircum 5) Rounds},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We give a deterministic algorithm in the CONGEST model that approximates the eccentricity of every vertex of a weighted planar network within a factor $1+\varepsilon$, and with it the diameter and the radius. The network is undirected, has $n$ vertices, hop diameter $D$, a known embedding and integer edge lengths polynomial in $n$, and $1/\varepsilon$ is polynomial in $n$. The algorithm takes $\Ot(D/\varepsilon^5)$ rounds. It uses approximate distances only: the separators are paths of an approximate shortest path tree, distances are routed through portals on these separators, and vertices with similar distance vectors to the portals are grouped into nets whose size is bounded by a single crossing property. We also show that the underlying recursive decomposition of a planar network, on a spanning tree of any depth, takes $\Ot(D)$ rounds deterministically.
\end{abstract}

\section{Introduction}

We work in the CONGEST model on a connected undirected planar network $G$ with $n$ vertices and hop diameter $D$. The embedding is known, and the edges have integer lengths in $[1,W]$ with $W\le n^{O(1)}$. Distances $d$ and eccentricities $\ecc$ refer to these lengths, and the length of an edge $yx$ is written $w(y,x)$. The notation $\Ot$ hides factors polylogarithmic in $n$.

\begin{theorem}[weighted eccentricities]\label{thm:main}
Let $G$ be a connected undirected planar network in the CONGEST model, with $n$ vertices, hop diameter $D$, a known embedding and integer edge lengths in $[1,W]$, $W\le n^{O(1)}$. For every $\varepsilon\in(0,1]$ with $1/\varepsilon\le n^{O(1)}$ there is an algorithm that, in $\Ot(D/\varepsilon^5)$ rounds and deterministically, lets every vertex $u$ learn a value $\Et(u)$ with
\[\ecc(u)\le\Et(u)\le(1+\varepsilon)\,\ecc(u).\]
So the diameter and the radius are found within a factor $1+\varepsilon$ in the same bound, by one more convergecast.
\end{theorem}

The recursive decomposition of~\cite[Section~6]{LP} on a spanning tree of unbounded depth is stated there in $\Ot(D^2)$ rounds, with a remark~\cite[Appendix~B.2]{LP} that computing the shortcuts for all faces of the bags of one level together gives $\Ot(D)$. Lemma~\ref{lem:G} below proves that remark with the separator algorithm of~\cite{ADW} for many vertex-disjoint subgraphs at once.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.42\textwidth}>{\raggedright\arraybackslash}p{0.52\textwidth}@{}}
\toprule
Bound for weighted planar networks in CONGEST & Rounds\\
\midrule
Previous best bound, $(1+\varepsilon)$-approximate diameter & $\Ot(D^3)+\mathrm{poly}(\log(nW)/\varepsilon)\cdot D^2$~\cite[Theorem~1.5]{LP}\\
Theorem~\ref{thm:main}, diameter and every eccentricity & $\Ot(D/\varepsilon^5)$, deterministic\\
\bottomrule
\end{tabular}
\caption{Round bounds for approximate eccentricities and the diameter.}
\end{table}

\paragraph{Where the improvement comes from.} The algorithm of~\cite{LP} computes exact distance labels of $\Ot(D)$ words, in $\Ot(D^3)$ rounds, to obtain an exact shortest path tree and exact distances on both sides of each separator, and its shortcuts carry these labels. Here every distance is approximate, from the $(1+\delta)$-approximate shortest paths of~\cite{RGHZL} in $\Ot(D/\delta^2)$ rounds. Two facts make approximate values enough.
\begin{itemize}
\item The separators are paths of an approximate shortest path tree $T$, so their total length is $O(\Delta\log^2n)$, where $\Delta$ is the eccentricity of the root. Portals spaced $\rho$ apart along them are $\Ot(1/\varepsilon)$ many. No shortest path property of the separators is used, only this length bound and the fact that the values of a vertex change by at most the length walked along the separator.
\item The rounded patterns of~\cite{approx}, which gives $\Ot(D+1/\varepsilon^4)$ rounds without lengths, are counted for exact values, but here they are collected as nets in the maximum norm. Two vertices with the same exact rounded pattern have approximate patterns within a constant number of levels, so a net with a larger radius has at most as many centres as there are exact patterns.
\end{itemize}

Section~\ref{sec:tools} lists the tools and proves the decomposition lemma. Sections~\ref{sec:setup} to~\ref{sec:ecc} give the algorithm, Section~\ref{sec:rounds} fixes the parameters and proves Theorem~\ref{thm:main}, and Sections~\ref{sec:checks} to~\ref{sec:scope} describe the numerical checks, the Lean formalization and the scope.

\section{Tools}\label{sec:tools}

Each tool runs in all bags of one depth of the decomposition at once, by the graph $\Gh$ of~\cite[Lemma~6.1]{LP}: it is planar, has hop diameter $O(D)$, maps the bags of one depth to node-disjoint subgraphs, and is simulated on $G$ with a factor $2$.

\paragraph{(T1) Approximate shortest paths~\cite{RGHZL}, in the form of~\cite[Theorem~5 and Corollary~6]{DGHSW}.} For node-disjoint connected subgraphs of a planar network and at most $\ell$ source sets in each, a deterministic algorithm computes, in $\Ot(\ell\,\delta^{-2}D)$ rounds, for each source set a forest inside its subgraph in which every vertex learns a value between its distance from the set and $1+\delta$ times it. The $\ell$ executions of~\cite[Corollary~6]{DGHSW} are combined by minor aggregations, which reduce to part-wise aggregations, so the bound and determinism carry over through (T2). A source $y$ with an offset $a$ is modelled by a pendant vertex at $y$ with an edge of length $a$, simulated by $y$. This keeps the network planar and raises the hop diameter by one.

\paragraph{(T2) Aggregation and tree operations~\cite[Lemmas~6 to~8]{ADW}, from~\cite{GH} and deterministic shortcut constructions.} For disjoint connected parts, one aggregation (sum, minimum or maximum) per part takes $\Ot(D)$ rounds deterministically. On a forest with known roots, ancestor and subtree sums for an associative operation also take $\Ot(D)$ rounds. So $k$ words are broadcast in every part in $\Ot(kD)$ rounds.

\paragraph{(T3) Decomposition~\cite[Definition~4.1, Section~6 and Appendix~B.2]{LP}.} It is computed deterministically on a given spanning tree $T$ in $\Ot(D)$ rounds by Lemma~\ref{lem:G}. It is a tree of bags of height $O(\log n)$, with root bag $V$, such that:
\begin{itemize}
\item $G[X]$ is connected, and the child bags of a non-leaf $X$ cover $G[X]$ (every edge of $G[X]$ lies in some $G[Y]$ for a child $Y$);
\item the \emph{separator} $S_X$, the set of vertices of $X$ in more than one child, is the disjoint union of $O(\log n)$ paths of $T$;
\item the forest $T[X]$ has $O(\log n)$ components;
\item every edge lies in at most two bags of one depth;
\item a leaf has $O(\varepsilon^{-1}\log^2n)$ vertices that lie on no separator of its ancestors;
\item every vertex knows the bags that hold it.
\end{itemize}

\begin{lemma}[decomposition in $\Ot(D)$]\label{lem:G}
The decomposition \emph{(T3)} on a given spanning tree $T$, of any depth, takes $\Ot(D)$ rounds deterministically.
\end{lemma}

\begin{proof}
The construction of~\cite[Section~4.2, Section~6 and Appendix~B.2]{LP} builds the bags level by level, in $O(\log n)$ levels. In a bag $X$, the vertices on the separator paths $\sigma_A$ of ancestor bags $A$ have weight $0$ and the others weight $1$, as in~\cite[Appendix~B.2]{LP}, and the forest $T[X]$, which has $O(\log n)$ components, is completed to a spanning tree $T'_X$ of $G[X]$ by $O(\log n)$ edges of $G[X]$. The separator of $X$ is a path $\sigma_X$ of $T'_X$ that, with one more edge $e_X$ (possibly not in $G$, drawn in a face of $G[X]$), closes a fundamental cycle whose interior and exterior each carry at most a constant fraction of the weight. Without its edges outside $T$, the path $\sigma_X$ is the union of $O(\log n)$ paths of $T$. Every child bag lies in the closed interior or the closed exterior of the cycle, and the vertices of $\sigma_X$ have weight $0$ in it, so a child carries at most $3/4$ of the weight of $X$, and a bag with at most twelve vertices of weight $1$ is a leaf. Then the child bags are formed from the components inside and outside the cycle and from a connectivity computation on an auxiliary graph in which some separator vertices are split. In~\cite{LP} the separator algorithm of~\cite{GP} and the connectivity algorithm run as black boxes in each bag, which costs $\Ot(D^2)$, and it is remarked there that a direct implementation gives $\Ot(D)$.

For one level, take the planar graph $\Gh$ of~\cite[Lemma~6.1]{LP}: a vertex in several bags of the level gets one copy per bag, joined to it by an edge. The bags then become vertex-disjoint connected subgraphs of $\Gh$, the hop diameter of $\Gh$ is $O(D)$, a round on $\Gh$ takes two rounds on $G$, and every vertex knows the rotation system of its copies. All steps of the level run on $\Gh$.

\emph{Separators.} Let the parts be the bags of the level that are not leaves, so each has more than twelve vertices of weight $1$ and the weights are $1/12$-proper. Every other vertex of $\Gh$ joins a part as a vertex of weight $0$, through a forest of shortest hop paths to the parts, with its forest edges added to the spanning tree of that part; such a vertex hangs off the bag at one bag vertex. Theorem~3 of~\cite{ADW}, applied to $\Gh$ and this partition with the spanning trees $T'_X$ plus the hanging forests, runs Algorithm~1 of~\cite{ADW} in all parts at once, deterministically in $\Ot(D)$ rounds. For each part it finds a path of its spanning tree and one more edge that together form a fundamental cycle whose interior and exterior each carry at most $3/4$ of the weight~\cite[Theorem~2 and Lemma~5]{ADW}. Restricted to the bag, the path is a path $\sigma_X$ of $T'_X$, since the hanging vertices meet the bag at one vertex each. If an end of the path is a hanging vertex, the closing curve is redrawn inside the face of $G[X]$ that contains it; $G[X]$ is connected, so this face is a disc and the split of the vertices of $X$ into inside and outside does not change. The weights moved are $0$, so the balance holds for $X$.

\emph{Other steps.} Completing $T[X]$ to $T'_X$, finding the components inside and outside the cycle, and the connectivity on the auxiliary graph (where each split pair of copies keeps an edge that only carries messages) are each $O(\log n)$ Bor\r{u}vka phases of part-wise aggregations over vertex-disjoint connected parts of $\Gh$, or of $\Gh$ with split copies, which stays planar with hop diameter $O(D)$. Each phase takes $\Ot(D)$ rounds by low-congestion shortcuts on planar graphs~\cite{GH},~\cite[Lemma~7]{ADW}.

So each level takes $\Ot(D)$ rounds, and $O(\log n)$ levels take $\Ot(D)$.
\end{proof}

\section{Setup}\label{sec:setup}

Fix a vertex $r$. By (T1) with accuracy $1$ we get a spanning tree $T$ with root $r$ in which the tree path from $r$ to $v$ has length $\ell(v)\le2\,d(r,v)$. Every vertex learns $\ell(v)$ by ancestor sums. Let $\Delta_r=\ecc(r)$ and $\tilde\Delta=\max_v\ell(v)$, found by one convergecast. Then $\Delta_r\le\tilde\Delta\le2\Delta_r$, and for every $u$
\[\ecc(u)\ge\mathrm{diam}/2\ge\Delta_r/2\ge\tilde\Delta/4.\]
Build the decomposition (T3) on $T$, of height $H-1$ with $H=O(\log n)$.

\paragraph{Chains.} The \emph{chain} of a vertex $v$ starts at the root and goes from $X$ to the child that holds $v$, as long as $v\notin S_X$ and $X$ is no leaf. Let $X^\circ$ be the set of vertices with $X$ on their chain. For a bag $X$ let $Q_X$ be the union of $S_A$ over the bags $A$ on the path from the root to $X$, with $A=X$ included. A vertex of $X$ off $S_X$ lies in exactly one child, by the definition of $S_X$, and every edge of $G[X]$ at it lies in that child, since the children cover $G[X]$. So by induction $X^\circ=X\setminus Q_A$ for the parent $A$ of $X$.

\begin{fact}[from~\cite{exact}]\label{fact:zero}
Let $X$ be a non-leaf bag, $u\in X^\circ\setminus S_X$, and $\pi$ a path in $G$ from $u$ whose vertices before its last one avoid $Q_X$. Then $\pi$ lies in $G[Y]$ for the child $Y$ of $X$ that holds $u$.
\end{fact}

\begin{proof}
Go along the chain from the root to $Y$. Suppose that all vertices of $\pi$ before its last one lie in $A^\circ$, and that all edges of $G$ at them lie in $G[A]$, which is true at the root. These vertices are off $S_A$, so each lies in exactly one child of $A$, which holds all its edges. Consecutive ones share an edge, so they share the child, which is the next bag on the chain of $u$. So the claim holds for that child. At $Y$ it says that all edges of $\pi$ lie in $G[Y]$.
\end{proof}

\paragraph{The tree $P_X$.} Every path of $S_A$ lies in the union of the tree paths from $r$ to its two ends. Let $E_X$ be the set of ends of the paths of $S_A$ for $A$ from the root to $X$, so $\abs{E_X}\le\kappa=O(\log^2n)$. Let $P_X$ be the union of the tree paths from $r$ to the vertices of $E_X$. It is a subtree of $T$ that contains $r$ and $Q_X$, and its total length is $w(P_X)\le\kappa\tilde\Delta$.

\begin{lemma}[$P_X$ near $X$]\label{lem:A}
Let $X$ have depth $k$ and parent $A$, and let $v\in X$.
\begin{enumerate}[(a)]
\item $v\in P_X$ if and only if $v$ lies on the tree path from $r$ to an end of a separator path of some bag of depth at most $k$.
\item For an end $e\in E_X\setminus E_A$, the tree path from $e$ up to its first vertex on $P_A$ lies in $X$, and so does that vertex.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) One direction is clear. Let $v$ lie on the tree path from $r$ to an end $e$ of a bag $B$ of depth at most $k$. If $B$ lies on the path from the root to $X$, then $v\in P_X$. Otherwise $e\notin X^\circ$, since the vertices of $X^\circ$ lie in no other bag of depth up to $k$. If $v\notin X^\circ$, then $v\in Q_A\subseteq P_X$. If $v\in X^\circ$, then the tree path from $e$ to $v$ enters $X^\circ$ from outside, so by Fact~\ref{fact:zero}, read backwards along the chain of $v$, it meets $Q_A$ at some vertex $q$ before $v$. Then $v$ is an ancestor of $q$ in $T$, and $P_X$ contains the tree path from $r$ to every vertex of $Q_X$. So $v\in P_X$.

(b) The end $e$ lies in $X$. If $e\notin X^\circ$, then $e\in Q_A\subseteq P_A$. Otherwise the tree path up from $e$ stays in $X^\circ$ until its first vertex on $Q_A$, by Fact~\ref{fact:zero}, and that vertex lies in $X$.
\end{proof}

\paragraph{Walk and corners.} Since $P_X$ is a tree, its complement in the plane is one open region, bounded by a closed walk around $P_X$ of length $L_X=2w(P_X)\le2\kappa\tilde\Delta$. The walk passes one corner per step. A \emph{corner} (an \emph{occurrence} $o$, at the vertex $x(o)$) is the angle at a vertex $x$ of $P_X$ between two edges of $P_X$ that are consecutive around $x$, or the full angle at a vertex of degree $1$. An edge of $G$ outside $P_X$ at $x$ lies in exactly one corner of $x$. Let $\walk(o,o')$ be the distance along the closed walk, in either direction.

\paragraph{Portals.} Let $\rho>0$ be as in Section~\ref{sec:rounds}. The \emph{portal vertices} $\Pi_X$ are those of $\Pi_A$ for the parent $A$ (none at the root), together with:
\begin{enumerate}[(i)]
\item the root $r$, and every $x\in P_X$ with $\floor{\ell(x)/\rho}>\floor{\ell(p)/\rho}$ for its parent $p$ in $T$;
\item every vertex of $P_X$ whose degree in $P_X$ is not $2$;
\item for every bag $A'$ on the path from the root to $X$, with $X$ included, every vertex of $P_X\cap A'$ whose parent in $T$ lies outside $A'$;
\item for a leaf $X$, all vertices of $X^\circ$.
\end{enumerate}
So $\Pi_A\subseteq\Pi_X$ for the parent $A$. Every tree path from $r$ has at most $\tilde\Delta/\rho+1$ vertices of type~(i), the tree $P_X$ is the union of $\kappa$ such paths, and $P_X\supseteq P_A$, so
\[\abs{\Pi_X\setminus X^\circ}\le\kappa(\tilde\Delta/\rho+3)+O(H\kappa+H\log n).\]
The \emph{portal occurrences} are the corners of portal vertices on $P_X$. Their number is $m_X\le2\abs{\Pi_X}+2\kappa$, since the degrees in $P_X$ sum to less than twice its number of vertices plus twice its leaves.

\begin{lemma}[portal above]\label{lem:B}
Let $o$ be a corner at $x\in P_X\cap X$. Walking from $o$ along the walk towards $r$, on the side of $o$, reaches a portal occurrence $p(o)$ at a vertex $p(x)\in X\cap\Pi_X$ after length $\ell(x)-\ell(p(x))<\rho$, through vertices of degree $2$ only.
\end{lemma}

\begin{proof}
If $x$ is a portal, then $p(o)=o$. Otherwise let $y$ be the first portal on the tree path up from $x$, which exists since $r$ is one. The vertices strictly between have degree $2$ in $P_X$, by~(ii), so the walk from $o$ on its side follows this path to a corner of $y$. The path stays in $X$: it can leave $X$ only after a vertex whose parent lies outside $X$, which is a portal by~(iii). Let $z$ be the first vertex on the path up from $x$ that is $r$ or whose parent has a smaller value $\floor{\ell/\rho}$. It is a portal by~(i), and $\floor{\ell(z)/\rho}=\floor{\ell(x)/\rho}$, so $\ell(x)-\ell(z)<\rho$. Since $y$ lies between $x$ and $z$, the claim follows.
\end{proof}

\begin{lemma}[description]\label{lem:D}
In $\Ot(D(\kappa+\abs{\Pi_X}))$ rounds, every vertex of $X$ learns the \emph{skeleton} of $P_X$ ($r$ and the vertices of degree other than $2$, their tree structure, their values $\ell$ and the cyclic order of their edges in $P_X$) and every portal vertex with its value $\ell$ and, if it lies on $P_X$, the skeleton edge it lies on. From this it computes $\walk(o,o')$ for all portal occurrences $o,o'$. Every $x\in P_X\cap X$ learns $p(x)$, and the corner of each of its edges.
\end{lemma}

\begin{proof}
The description of $P_A$ is known in $A\supseteq X$ from the parent. Membership in $P_X$ is decided in $X$ by subtree sums over $T$, once per depth, by Lemma~\ref{lem:A}(a). The new part of $P_X$ lies in $X$ by Lemma~\ref{lem:A}(b), so its skeleton vertices, its portals and the vertices where it meets $P_A$ are found by subtree sums and ancestor sums on the forest $T[X]$, by (T2). The new items, $O(\kappa+\abs{\Pi_X})$ words, are broadcast in $X$. The position of a corner on the walk is the sum of the lengths of the parts of $P_X$ passed before it, which the skeleton and the values $\ell$ determine. The vertex $p(x)$ is the nearest portal ancestor, an ancestor sum on $T[X]$ by Lemma~\ref{lem:B}. A vertex $x\in P_X$ knows its parent and which of its children lie on $P_X$, so it knows its corners.
\end{proof}

\section{Values on one bag}\label{sec:values}

Let $X$ be a non-leaf bag and $I_X=X\setminus P_X$. Then $I_X\subseteq X^\circ\setminus S_X$. Let $W'_X$ be the graph with the vertices of $I_X$, the edges of $G$ between them, and for every edge from $y\in I_X$ to $x\in P_X$ an arc from $y$ to the occurrence of its corner, so occurrences are sinks. The graph $W''_X$ adds a cycle with one node $\bar o$ per occurrence $o$ of the walk, in walk order, with edges in both directions between consecutive nodes of the length of the edge of $P_X$ passed, and an arc from $o$ to $\bar o$ of length $0$. Let $f_v(o)$ be the distance from $v$ to $o$ in $W'_X$ and
\[\tau_v(o)=\min_{o'}\bigl(f_v(o')+\walk(o',o)\bigr),\]
which is the distance from $v$ to $\bar o$ in $W''_X$. The graph $W''_X$ is a directed plane graph in a closed disc with the cycle as its boundary. Every edge maps to an edge of $G$, so:
\begin{enumerate}[(F1)]
\item $\tau_v(o)\ge d(v,x(o))$;
\item $\abs{\tau_v(o)-\tau_v(o')}\le\walk(o,o')$;
\item $\min_o\tau_v(o)\le d(v,r)$: a shortest path from $v$ to $r$ up to its first vertex on $P_X$ is a path of $W'_X$, by Fact~\ref{fact:zero}, since its earlier vertices avoid $P_X\supseteq Q_X$. So all values of $\tau_v$ are at most $\tau_{\max}=\Delta_r+L_X/2\le2\kappa\tilde\Delta$.
\end{enumerate}

\begin{lemma}[formula]\label{lem:1}
Let $u,v\in X^\circ\setminus P_X$ lie in different children of $X$. Then
\[d(u,v)=\min\{d(u,x(o))+\tau_v(o):o\text{ a corner with }x(o)\in X\}.\]
\end{lemma}

\begin{proof}
Each term is at least $d(u,v)$ by (F1). A shortest path $\pi$ from $u$ to $v$ meets $S_X\subseteq P_X$, and so $P_X$, since otherwise it lies in the child of $u$ by Fact~\ref{fact:zero}. Let $b$ be its last vertex on $P_X$. The part from $b$ to $v$ has no vertex on $P_X$ before $b$, so by Fact~\ref{fact:zero} it lies in $G[X]$, and its vertices other than $b$ lie in $I_X$. It is a path in $W'_X$ from $v$ to the occurrence $o$ of the corner that holds its last edge. Since $b\in X$, the term at $o$ is at most $d(u,b)+d(b,v)$.
\end{proof}

\begin{lemma}[arcs, from~\cite{approx}]\label{lem:arcs}
Let $u,v\in I_X$, let $f=\tau_u-\tau_v$ on the occurrences, and let $c$ be a number. Then $\{o:f(o)>c\}$ is an arc of the walk, or empty, or everything. The same holds for $\{o:f(o)<c\}$.
\end{lemma}

\begin{proof}
Otherwise there are positions $p_1,p_2,p_3,p_4$ in cyclic order with $f(p_2),f(p_4)>c\ge f(p_1),f(p_3)$. Take shortest paths $\pi_1,\pi_3$ in $W''_X$ from $u$ to $\bar p_1,\bar p_3$, and $\sigma_2,\sigma_4$ from $v$ to $\bar p_2,\bar p_4$. The set $\pi_1\cup\pi_3$ is connected and holds $\bar p_1$ and $\bar p_3$, so in the disc it separates $\bar p_2$ from $\bar p_4$, or contains one of them. So $\sigma_j$ meets $\pi_i$ at a vertex, for some $j\in\{2,4\}$ and $i\in\{1,3\}$. Exchange the parts after that vertex. Both paths are directed towards the boundary, so $\tau_u(p_j)+\tau_v(p_i)\le\tau_u(p_i)+\tau_v(p_j)$, that is, $f(p_j)\le f(p_i)$. This contradicts $f(p_j)>c\ge f(p_i)$. The second claim follows by exchanging $u$ and $v$.
\end{proof}

Let $\hat o_1,\dots,\hat o_m$, with $m=m_X$, be the portal occurrences in walk order from a fixed first one. Let $g_v(i)=\tau_v(\hat o_i)-\tau_v(\hat o_1)$, so $\abs{g_v(i)}\le L_X/2$ by (F2), and let $r_v(i)=\floor{g_v(i)/\rho}$, which takes at most $Y\le L_X/\rho+2$ values.

\begin{lemma}[single crossing, from~\cite{approx}]\label{lem:2}
For $u,v\in I_X$ the sequence $g_u-g_v$, with zeros removed, has at most one change of sign.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:arcs} with $c=f(\hat o_1)$. The positions with $g_u-g_v>0$ lie in an arc that does not hold $\hat o_1$, and so do those with $g_u-g_v<0$. So each is an interval of the linear order $\hat o_2,\dots,\hat o_m$, and the two intervals are disjoint.
\end{proof}

\begin{lemma}[count, from~\cite{approx}]\label{lem:3}
The vectors $r_v$, $v\in I_X$, take at most $1+N+N(N-1)/2$ values, with $N=mY$.
\end{lemma}

\begin{proof}
Let $v$ correspond to the set $A_v=\{(i,y):g_v(i)\ge y\rho\}$ of grid points, with $1\le i\le m$ and $y$ over the $Y$ levels. The set determines $r_v$. This family shatters no three points. Two points with equal $i$ cannot be shattered, since $A_v$ is monotone in $y$. If $i_1<i_2<i_3$, shattering gives $v$ with the first and the third point but not the second, and $z$ with the second but not the others. Then $g_v-g_z$ is positive, negative, positive at $i_1,i_2,i_3$, against Lemma~\ref{lem:2}. So the VC dimension is at most $2$, and the Sauer-Shelah lemma gives the bound.
\end{proof}

\begin{lemma}[computed values]\label{lem:C}
In $\Ot(m_X\delta^{-2}D)$ rounds every $v\in I_X$ learns values $\hat\tau_v(i)$ with
\[\tau_v(\hat o_i)\le\hat\tau_v(i)\le\tau_v(\hat o_i)+\eta,\qquad\eta=2\rho+\delta(\tau_{\max}+\rho).\]
\end{lemma}

\begin{proof}
For each portal occurrence $\hat o_j$ run (T1) in every component of $G[I_X]$, with one source per edge from $y\in I_X$ to $x\in P_X$ whose corner $o$ has $p(o)=\hat o_j$, at $y$, with offset $w(y,x)+\walk(o,\hat o_j)$. By Lemma~\ref{lem:D}, the vertex $x$ knows $p(o)$ and the length $\ell(x)-\ell(p(x))=\walk(o,p(o))$ and tells $y$. This gives $\hat g_v(j)$ between $\min\{f_v(o)+\walk(o,\hat o_j):p(o)=\hat o_j\}$ and $1+\delta$ times it. Let
\[\hat\tau_v(i)=\min_j\bigl(\hat g_v(j)+\walk(\hat o_j,\hat o_i)\bigr).\]
Each term is at least $f_v(o)+\walk(o,\hat o_i)\ge\tau_v(\hat o_i)$ for some corner $o$. Conversely let $o$ attain $\tau_v(\hat o_i)$ and let $\hat o_j=p(o)$. Then $\walk(o,\hat o_j)<\rho$ by Lemma~\ref{lem:B}, and
\[\hat\tau_v(i)\le(1+\delta)\bigl(f_v(o)+\walk(o,\hat o_j)\bigr)+\walk(\hat o_j,\hat o_i)\le\tau_v(\hat o_i)+2\rho+\delta(\tau_{\max}+\rho).\qedhere\]
\end{proof}

\section{Distances to portals}\label{sec:dist}

\begin{lemma}[invariant]\label{lem:E}
For every bag $X$, every $v\in X$ knows, for every $c\in\Pi_X$, a value $e_v(c)$ with
\[d(v,c)\le e_v(c)\le d(v,c)+\err_X,\qquad\err_X=\dep(X)\,(2\rho+\eta+4\delta\tilde\Delta)+4\delta\tilde\Delta.\]
\end{lemma}

\paragraph{Algorithm.} At the root, run (T1) from every portal, which are $\abs{\Pi_{\mathrm{root}}}$ runs on $G$. Let $X$ have parent $A$, and let $v\in X\subseteq A$. For $c\in\Pi_A$ keep $e_v(c)$ from $A$. For a new portal $c\in\Pi_X\setminus\Pi_A$, which lies in $X$ by Lemma~\ref{lem:A}(b), run (T1) from $c$ inside $G[X]$, giving $b_v(c)$, and let $c$ broadcast its row $(e_c(c''))_{c''\in\Pi_A}$ in $X$. Then
\[e_v(c)=\min\Bigl(b_v(c),\ \min_{c''}\bigl(h_v(c'')+e_c(c'')\bigr)\Bigr),\]
where for $v\in I_A$ the value $h_v(c'')$ is the least $\hat\tau^A_v$ over the portal occurrences of $A$ at $c''$, and for $v\in P_A$ it is $\ell(v)-\ell(p(v))$ at $c''=p(v)$, with $p$ taken for the bag $A$ (here $v\in A$, so $p(v)\in\Pi_A$ by Lemma~\ref{lem:B}).

\begin{proof}[Proof of Lemma~\ref{lem:E}]
Every value is the length of a walk or a sum of upper bounds on distances, by (F1), so it is at least $d(v,c)$. Let $\pi$ be a shortest path from $v$ to $c$. We distinguish three cases.

(i) Suppose that $\pi$ avoids $P_A$. Then $v\in X\setminus Q_A=X^\circ$, and $\pi$ lies in $G[X]$ by Fact~\ref{fact:zero} for $A$. So $b_v(c)\le(1+\delta)\,d(v,c)\le d(v,c)+4\delta\tilde\Delta$, since $d(v,c)\le d(v,r)+d(r,c)\le2\Delta_r\le2\tilde\Delta$. The same bound gives the claim at the root.

(ii) Suppose that $v\in P_A$. Then $e_c(p(v))\le d(c,v)+\rho+\err_A$ by the invariant for $A$, and $h_v(p(v))<\rho$.

(iii) Otherwise $v\in I_A$; let $p$ be the first vertex of $\pi$ on $P_A$. The part of $\pi$ before $p$ avoids $P_A\supseteq Q_A$, so by Fact~\ref{fact:zero} it is a path of $W'_A$ to the occurrence $o$ of its last corner, and $f^A_v(o)\le d(v,p)$. By Lemma~\ref{lem:B} and (F2), $\tau^A_v(p(o))<d(v,p)+\rho$, and by Lemma~\ref{lem:C} the computed value is less than $d(v,p)+\rho+\eta$. With $c''=x(p(o))$ we have $d(c'',p)<\rho$, so $e_c(c'')<d(c,p)+\rho+\err_A$.

In case (i) the value is at most $d(v,c)+4\delta\tilde\Delta\le d(v,c)+\err_A$, and in the other cases the sum is at most $d(v,c)+2\rho+\eta+\err_A$.
\end{proof}

\section{Eccentricities}\label{sec:ecc}

\paragraph{Nets.} Let $X$ be a non-leaf bag. Every $v\in I_X$ forms $\hat r_v(i)=\floor{(\hat\tau_v(i)-\hat\tau_v(1))/\rho}$. By Lemma~\ref{lem:C}, $\abs{\hat r_v(i)-r_v(i)}\le k_0=\ceil{2\eta/\rho}+1$. Choose \emph{centres} greedily: as long as some vertex is not covered, the one with the least identifier becomes a centre $C$, broadcasts its vector $R_C=\hat r_C$ in $X$, and covers every $v$ with $\max_i\abs{\hat r_v(i)-R_C(i)}\le2k_0$. Each vertex is assigned to the first centre that covers it.

\begin{lemma}[number of centres]\label{lem:F}
There are at most $1+N+N(N-1)/2$ centres.
\end{lemma}

\begin{proof}
Two centres are more than $2k_0$ apart in the maximum norm. Two vertices with equal $r$ have vectors $\hat r$ within $2k_0$. So the centres have distinct vectors $r$, and Lemma~\ref{lem:3} bounds their number.
\end{proof}

\paragraph{Tokens.} The \emph{offset} of $v$ is $\hat\tau_v(1)$. For each centre $C$, compute by aggregations over $X$ (on the image of $X$ in $\Gh$, since $I_X$ need not be connected) the largest offset among the vertices assigned to $C$, the child of a vertex that attains it, and the largest offset among assigned vertices in another child. All of this, with the vectors $R_C$, is broadcast in $X$.

For a vertex $u$ and a bag $X$ on its chain, let $E_X(u)$ be the maximum of:
\begin{enumerate}[(a)]
\item $e_u(c)$ for $c\in\Pi_X$;
\item if $X$ is no leaf and $u\in P_X$: the value $\max_{v\in X^\circ}e_v(p(u))$, found by one aggregation per portal;
\item if $X$ is no leaf and $u\in I_X$: for each centre $C$, the value
\[\val(u,C)=\min_i\bigl(e_u(x(\hat o_i))+\omega+\rho\,R_C(i)\bigr),\]
where $\omega$ is the largest offset of the token in a child other than that of $u$; a centre with no assigned vertex outside the child of $u$ is skipped.
\end{enumerate}
Let $E'(u)$ be the maximum of $E_X(u)$ over the chain, and let
\[\Et(u)=E'(u)+\eta+(2k_0+1)\rho.\]
All of this is local.

\begin{lemma}\label{lem:5}
With $\err$ the bound of Lemma~\ref{lem:E} at depth $H$,
\[\ecc(u)-\eta-(2k_0+1)\rho\le E'(u)\le\ecc(u)+(2k_0+2)\rho+\eta+\err.\]
\end{lemma}

\begin{proof}
\emph{Upper bound.} The values (a) are at most $d(u,c)+\err$. In (b), the maximum is $e_v(p(u))\le d(v,u)+\rho+\err$ for some $v$. In (c), let $v'$ attain $\omega$. Then $v'$ lies in another child than $u$, $\omega=\hat\tau_{v'}(1)$ and $R_C\le\hat r_{v'}+2k_0$. So $\omega+\rho R_C(i)\le\hat\tau_{v'}(i)+2k_0\rho\le\tau_{v'}(\hat o_i)+\eta+2k_0\rho$. A shortest path from $u$ to $v'$ meets $P_X$, as in Lemma~\ref{lem:1}. Let $b$ be its last vertex on $P_X$ and $o_b$ the corner of its last edge. Then $\tau_{v'}(o_b)\le d(v',b)$, and the portal occurrence $p(o_b)$ gives $\tau_{v'}(p(o_b))<d(v',b)+\rho$ and $e_u(p(b))\le d(u,b)+\rho+\err$. So $\val(u,C)\le d(u,v')+(2k_0+2)\rho+\eta+\err$.

\emph{Lower bound.} Let $v$ be any vertex and $X$ the last bag on both chains. Then $u,v\in X^\circ$.
\begin{itemize}
\item If $X$ is a leaf, then $v\in\Pi_X$ by~(iv), and (a) gives $e_u(v)\ge d(u,v)$.
\item If $u\in P_X$, then (b) gives $e_v(p(u))\ge d(v,p(u))\ge d(u,v)-\rho$.
\item If $v\in P_X$, then (a) with $c=p(v)$ gives the same.
\item Otherwise $u,v\in I_X$ lie in different children. Let $C$ be the centre of $v$. Then $R_C\ge\hat r_v-2k_0$, so $\rho R_C(i)\ge\hat\tau_v(i)-\hat\tau_v(1)-(2k_0+1)\rho$. The token offset in a child other than that of $u$ is at least $\hat\tau_v(1)$. So for every $i$ the term is at least $e_u(x(\hat o_i))+\tau_v(\hat o_i)-(2k_0+1)\rho\ge d(u,v)-(2k_0+1)\rho$, by (F1) and the triangle inequality.\qedhere
\end{itemize}
\end{proof}

\section{Parameters and rounds}\label{sec:rounds}

Here $H$ and $\kappa$ stand for the a priori bounds $O(\log n)$ on the height and $O(\log^2n)$ on the number of ends, known to every vertex. Let
\[\rho=\frac{\varepsilon\tilde\Delta}{176H},\qquad\delta=\frac{\rho}{4\kappa\tilde\Delta}=\frac{\varepsilon}{704\,\kappa H}.\]

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We have $\tau_{\max}+\rho\le4\kappa\tilde\Delta$, so $\eta\le3\rho$, $k_0\le7$, $4\delta\tilde\Delta\le\rho/\kappa\le\rho$, and $\err\le H(2\rho+3\rho+\rho)+\rho\le7H\rho$. By Lemma~\ref{lem:5},
\[\ecc(u)\le\Et(u)\le\ecc(u)+(4k_0+3)\rho+2\eta+\err\le\ecc(u)+44H\rho=\ecc(u)+\varepsilon\tilde\Delta/4\le(1+\varepsilon)\,\ecc(u).\]
Here $m_X=\Ot(1/\varepsilon)$ and $Y=\Ot(1/\varepsilon)$, so $N=\Ot(1/\varepsilon^2)$ and there are $\Ot(1/\varepsilon^4)$ centres. The rounds, with all bags of one depth in parallel and $O(\log n)$ depths, are as follows.
\begin{itemize}
\item The tree $T$: $\Ot(D)$.
\item The decomposition (T3): $\Ot(D)$, by Lemma~\ref{lem:G}.
\item Lemma~\ref{lem:D}: $\Ot(D/\varepsilon)$.
\item Lemma~\ref{lem:C}: $\Ot(m_XD/\delta^2)=\Ot(D/\varepsilon^3)$.
\item Lemma~\ref{lem:E}: $\Ot(D/\varepsilon^3)$ for the runs and $\Ot(D/\varepsilon^2)$ for the rows.
\item The nets: each of the $\Ot(1/\varepsilon^4)$ centres broadcasts $m_X$ words, $\Ot(D/\varepsilon^5)$.
\item Tokens and the values (b): $\Ot(D/\varepsilon^4)$.
\end{itemize}
The total is $\Ot(D/\varepsilon^5)$.

Every step is deterministic. The approximate shortest paths of~\cite{RGHZL} are deterministic~\cite[Theorem~5]{DGHSW}, and they and all other steps consist of part-wise aggregations, tree operations and local computation, which are deterministic by (T2). In the decomposition, each randomized step of~\cite{LP} has a deterministic replacement: the shortcuts by~\cite[Lemma~6]{ADW}; the separator, its biconnectivity augmentation and orientation by~\cite[Theorem~3]{ADW}; the random delays are not needed, since all bags of a level form one partition of $\Gh$; connectivity and the components inside and outside the cycle by Bor\r{u}vka phases with the deterministic star merging of~\cite[Section~5.1]{ADW} in place of coin flips; tree orientation and subtree sums by~\cite[Lemma~8]{ADW}; the hanging forests by a multi-source breadth-first search. Ancestor sums for an associative operation are computed by the fragment merging of~\cite[Appendix~B.1]{LP}, in $O(\log n)$ phases of part-wise aggregations, with the same deterministic star merging. The face and dual tree operations are the deterministic ones of~\cite[Lemmas~9 to~11]{ADW}, and the virtual nodes of~\cite{RGHZL} are simulated over a breadth-first search tree of $G$. The greedy nets are deterministic by construction.
\end{proof}

\section{Numerical checks}\label{sec:checks}

The script \path{wdiam.py}, in the folder \path{laif/approximate-weighted-diameter-of-planar-networks/sim} of the repository \url{https://github.com/ssenge/LAIF}, builds random Delaunay graphs with $30$ to $140$ vertices, some edges removed, and integer lengths up to $1$, $5$, $100$ or $10000$. It takes $T$ from Dijkstra's algorithm on lengths perturbed by up to a factor $1+\delta$, $\delta\in\{0,0.01,0.05\}$, so $T$ is a $(1+\delta)$-approximate shortest path tree, and perturbs every computed distance by a relative error of up to $0$, $0.2\%$ or $1\%$. Its decomposition takes as separator of a bag the tree paths, inside the bag, from two of its vertices up to the top of their component of $T[X]$, chosen among a few random pairs. It has the properties used here, but it is not the decomposition of~\cite{LP}. On each instance it asserts:
\begin{itemize}
\item that $P_X$ contains the separators, that the walk is the Euler tour of $P_X$, and that its length is at most twice the sum of the tree paths;
\item Lemma~\ref{lem:B} (a portal occurrence less than $\rho$ up the walk from every corner), Lemma~\ref{lem:1} on random pairs, the single crossing of Lemma~\ref{lem:2} and the count of Lemma~\ref{lem:3};
\item Lemma~\ref{lem:C}, Lemma~\ref{lem:F} (at most as many centres as exact rounded patterns), and Lemma~\ref{lem:E} for every pair of vertex and portal;
\item both bounds of Lemma~\ref{lem:5} for every vertex, against exact eccentricities.
\end{itemize}
A run of $10$ minutes passed $3830$ instances, with decompositions of height up to $12$, at most $89$ centres in a bag and at most $122$ exact rounded patterns. There are three negative controls, each of which must fail on some instance: without the skeleton portals~(ii), Lemma~\ref{lem:B} fails; Lemma~\ref{lem:1} for two vertices in one child fails; and nets of radius $0$ can have more centres than there are exact patterns.

\section{Lean formalization}\label{sec:lean}

Lean covers the value bounds of Lemmas~\ref{lem:C} and~\ref{lem:F}, the rounding step, the count of Lemma~\ref{lem:3}, given the single crossing and the bound $\abs{g_v(i)}\le L_X/2$, the gap of Lemma~\ref{lem:B}, the error budget of Lemma~\ref{lem:E} given its case bounds, the arithmetic of Lemma~\ref{lem:5}, and the properness, weight decay and height of Lemma~\ref{lem:G} given the balance of~\cite[Theorem~3 with Theorem~2 and Lemma~5]{ADW}, in an abstract form. The files are in the folder \path{laif/approximate-weighted-diameter-of-planar-networks/lean} of the repository \url{https://github.com/ssenge/LAIF}. They use Lean~4 (v4.36.0-rc1) with Mathlib at revision \texttt{d875a8d} and the standard axioms only. The main theorems are the following.
\begin{itemize}
\item \path{tauHat_bounds} (Lemma~\ref{lem:C}): for abstract corners, a symmetric $\walk$ with the triangle inequality, portals within $\rho$, and computed values that satisfy the two bounds of (T1), the value $\hat\tau$ lies between $\tau$ and $\tau+2\rho+\delta(\tau+\rho)$.
\item \path{card_centres_le} (Lemma~\ref{lem:F}): if computed patterns are within $k$ of exact ones and centres are pairwise more than $2k$ apart, then there are at most as many centres as distinct exact patterns. The pairwise step of the greedy rule is \path{greedy_sep}, and the bound $k_0$ comes from \path{floor_div_sub_le}.
\item \path{card_levelSets_le}, \path{card_rounded_le} and \path{card_rounded_le_of_abs} (Lemma~\ref{lem:3}): patterns that pairwise cross at most once, with $\abs{g_v(i)}\le L_X/2$, have at most $1+N+N(N-1)/2$ rounded vectors.
\item \path{lemmaB_gap} (Lemma~\ref{lem:B}): if $\floor{\ell/\rho}$ is constant along the tree path from $x$ up to $z$, every vertex up to $z$ is within less than $\rho$ of $x$.
\item \path{lemmaE_step}, \path{lemmaE_root}, \path{lemmaE_bound} (Lemma~\ref{lem:E}): each of the three case bounds gives the step of the error, and the errors sum over the depth.
\item \path{lemma5_max}, \path{lemma5_upper_c}, \path{lemma5_lower_c} (Lemma~\ref{lem:5}): the bounds on the maximum and on the values (c), from the inequalities used in the proof.
\item \path{proper_of_card}, \path{child_weight_le}, \path{depth_bound}, \path{chain_depth_bound} (Lemma~\ref{lem:G}): properness, the $3/4$ decay and the height, where the balance of the separator sides and the fact that each child lies in a closed side of the cycle are hypotheses.
\end{itemize}
Not formalized are: the decomposition, the steps of Lemma~\ref{lem:G} on $\Gh$, that each child bag lies in a closed side of the separator cycle, the walk and its portals, Lemmas~\ref{lem:A}, \ref{lem:D} and~\ref{lem:1}, Lemma~\ref{lem:B} apart from the gap (that $z$ is a portal, that the path stays in $X$ and has degree $2$ inside), the case analysis of Lemma~\ref{lem:E} (which case applies, the bounds on its terms and that every value is at least $d$), the case analysis of Lemma~\ref{lem:5} and the inequalities it combines, the single crossing of Lemma~\ref{lem:2}, the bound $\abs{g_v(i)}\le L_X/2$ of (F2), the round counts, and the cited tools.

\section{Scope}\label{sec:scope}

\begin{itemize}
\item The decomposition (T3) and its steps other than the separators are taken from~\cite{LP}, the separators in all bags of one level from~\cite[Theorem~3]{ADW}, the approximate shortest paths from~\cite{RGHZL} and~\cite{DGHSW}, the aggregation and tree operations from~\cite{GH} and~\cite{ADW}, and the derandomized steps from~\cite{ADW}, as stated there. The decomposition of~\cite{LP} is built on an exact shortest path tree; here it runs on the approximate tree, and it is noted in~\cite{LP} that the separator algorithm of~\cite{GP} does not depend on the tree.
\item The simulation of Section~\ref{sec:checks} checks the lemmas of Sections~\ref{sec:setup} to~\ref{sec:ecc} on a simpler decomposition and with simulated errors. It does not run the distributed algorithm and does not measure rounds.
\end{itemize}

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content. Claude Opus 5.5 and Claude Opus 5.6 (Anthropic) were used throughout this research: to explore approaches, to develop and check proofs, to write the check scripts, and to draft the text.

\end{document}